\documentclass[11pt,a4paper]{article}
\usepackage[left=28mm,right=28mm,top=25mm,bottom=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{needspace}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\setlist{itemsep=2pt,topsep=4pt}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem*{definition}{Definition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\id}{\mathrm{id}}
\DeclareMathOperator{\inv}{inv}
\newcommand{\sigcount}[1]{\lvert#1\rvert_{\sigma^{\pm1}}}
\newcommand{\taucount}[1]{\lvert#1\rvert_\tau}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\hypersetup{pdftitle={Uniqueness of the furthest element in a Cayley graph of the symmetric group},pdfauthor={Sofia Alaniya},pdfsubject={Uniqueness at maximal word length and a simplified upper-bound proof},pdfkeywords={symmetric group, Cayley graph, word length, diameter}}
\title{Uniqueness of the furthest element\\
in a Cayley graph of the symmetric group}
\author{Sofia Alaniya\thanks{Email:
\href{mailto:sofia.alaniya21@imperial.ac.uk}{\nolinkurl{sofia.alaniya21@imperial.ac.uk}};
\href{mailto:sofia123.uk@gmail.com}{\nolinkurl{sofia123.uk@gmail.com}}.}}
\date{}
\begin{document}
\maketitle

\begin{abstract}
We prove that, for every $n\ge4$, the permutation
$[1,0,n-1,n-2,\ldots,2]$ is the unique element of maximal word length
in $S_n$ with respect to the cycle $(0\,1\,\ldots\,n-1)$, its inverse,
and the transposition $(0\,1)$. We also give a simplified proof of the
sharp upper bound $\binom n2$ established by Uskov et al.
The key new ingredient is a unit shift of a periodic lift, which
produces a cycle winding around the circle and gives access to all
other nontrivial cycles. The proof is self-contained and requires
no finite computational certificate.
\end{abstract}

\section{Introduction}

Let $S_n$ be the symmetric group on $\{0,\ldots,n-1\}$.
Consider the $n$-cycle
\[
 \sigma=(0\,1\,\ldots\,n-1)
\]
and the transposition $\tau=(0\,1)$.
These permutations generate $S_n$.
For $p\in S_n$, let $\ell(p)$ denote the least length of a word
in $\sigma,\sigma^{-1},\tau$ representing $p$.

We write permutations in one-line notation,
\[
 p=[p(0),\ldots,p(n-1)],
\]
and compose them by $(pq)(i)=p(q(i))$.

\begin{theorem}\label{thm:main}
Let $n\ge4$ and $p_*=[1,0,n-1,n-2,\ldots,2]$. Then
\[
 \ell(p_*)=\binom n2,\qquad
 \ell(p)\le\binom n2-1\quad\text{for every }p\ne p_*.
\]
\end{theorem}

The upper bound $\ell(p)\le\binom n2$ was proved by
Uskov et al.~\cite[Theorem 1.1]{LRX}.
The value $\ell(p_*)=\binom n2$ follows from Antiufeev's formula
for the word lengths of the circular reflections $p_r(i)=r-i\pmod n$
\cite[Theorem 1]{Antiufeev}.
The new assertion of Theorem~\ref{thm:main} is the strict bound for
every $p\ne p_*$, which establishes uniqueness. We also give a
simplified proof of the upper bound.

Chervov et al.~\cite[Section 4.1]{CayleyPyRL} conjectured that $p_*$
is the unique element of maximal word length. This conjecture is also recorded in
OEIS A186783~\cite{OEIS} and discussed by Uskov
et al.~\cite[Section 1.1]{LRX}.

Our proof builds on the minimizing-lift construction and word-realization
arguments of Uskov et al.~\cite[Sections 5.1--5.5 and 5.7.2]{LRX}.
We introduce a unit shift of the lift, which simplifies the upper-bound
argument.
The proof works for every $n\ge4$ without a finite computational certificate.

The quadratic scale was already known: Babai, Kantor, and Lubotzky
\cite[pp.~507, 510]{BKL} obtained a lower bound by counting cyclic orders
of triples; Tan~\cite[Section 3]{Tan} gives an elementary account of
quadratic bounds for these generators.
Zubov~\cite{Zubov} studies representations alternating powers of a full
cycle with a transposition. Kravaris~\cite[Theorem 1]{Kravaris} proves
that this word metric embeds into $L_1$ with distortion bounded
independently of $n$. The older computer-operation problem allows
rotation in only one direction; see Glushkov~\cite{Glushkov} and the
survey of Glukhov and Zubov~\cite[pp.~21--22]{GlukhovZubov}.

For the upper bound, we choose integer displacements on a circle
with zero sum and minimum sum of squares. The key idea behind our
simplification is to increase every displacement by one. Their sum
then becomes $n$, so at least one cycle winds around the whole circle.
Following this cycle gives access to all other nontrivial cycles.
We estimate separately the number of letters $\tau$ and the total
number of letters $\sigma^{\pm1}$ in the constructed word.
Equality in the displacement bounds permits another minimizing choice,
which saves a move unless the target is a reflection.
The proof is completed by establishing the matching lower bound.

\section{Configurations and minimizing lifts}\label{sec:setup}

Throughout the paper, $n\ge4$ and $N=\binom n2$.
Fix $p\in S_n$.

\subsection{Words and configurations}\label{sec:model}

We shall construct words representing $p$ by describing right
multiplication by the generators geometrically. For this purpose,
we use the following model on a regular $n$-gon.

\begin{definition}[Configurations]
Number the vertices of a regular $n$-gon clockwise by $\Z/n\Z$.
A configuration consists of a placement of the labels $0,\ldots,n-1$,
one at each vertex, and a distinguished vertex called the \emph{cursor}.
Track the cursor by an integer $J$, whose residue modulo $n$ is its
vertex. Reading the labels at vertices $J,J+1,\ldots,J+n-1$ gives the
represented permutation. Initially $J=0$ and label $i$ occupies vertex $i$.
\end{definition}

Right multiplication on the represented permutation is described by the following operations:
\[
\begin{array}{c|c|l}
 \text{generator}&\text{cursor}&\text{labels}\\ \hline
 \sigma&J\mapsto J+1&\text{unchanged}\\
 \sigma^{-1}&J\mapsto J-1&\text{unchanged}\\
 \tau&\text{unchanged}&\text{exchange the labels at }J,J+1.
\end{array}
\]
We call the operations corresponding to $\sigma^{\pm1}$ \emph{rotations}
and those corresponding to $\tau$ \emph{exchanges}.
The vertices remain fixed. A \emph{cyclic interval} is a set of
consecutive vertices. Figure~\ref{fig:circle-model} illustrates the model.

\begin{figure}[!t]
\centering
\begin{tikzpicture}[
  label vertex/.style={circle,draw=black,line width=.45pt,fill=white,
    inner sep=0pt,minimum size=5.8mm,font=\normalsize},
  vertex number/.style={font=\scriptsize,inner sep=0pt},
  cursor/.style={-{Latex[length=2.2mm,width=1.5mm]},line width=.85pt}]
\newcommand{\circleconfiguration}[4]{%
  \begin{scope}[xshift=#1cm]
    \foreach \i in {0,...,5} {
      \coordinate (v\i) at ({90-60*\i}:1.05);
      \node[vertex number] at
        ({1.38*cos(90-60*\i)+.23*sin(90-60*\i)},
         {1.38*sin(90-60*\i)-.23*cos(90-60*\i)}) {$\i$};
    }
    \draw[line width=.4pt,black!55]
      (v0)--(v1)--(v2)--(v3)--(v4)--(v5)--cycle;
    \foreach \i/\value in {#2}
      \node[label vertex] at (v\i) {$\value$};
    \draw[cursor] ({90-60*#3}:1.92)--({90-60*#3}:1.37);
    \node[font=\small] at (0,-1.92) {$#4$};
  \end{scope}%
}
\circleconfiguration{0}{0/1,1/0,2/5,3/4,4/3,5/2}{0}
  {q=[1,0,5,4,3,2]}
\circleconfiguration{5}{0/1,1/0,2/5,3/4,4/3,5/2}{1}
  {q\sigma=[0,5,4,3,2,1]}
\circleconfiguration{10}{0/0,1/1,2/5,3/4,4/3,5/2}{0}
  {q\tau=[0,1,5,4,3,2]}
\end{tikzpicture}
\caption{The circle model. Small outer numbers identify the fixed vertices;
circled numbers are labels, read clockwise from the arrow marking the cursor.
Both operations are applied to the left-hand configuration:
\(\sigma\) moves the cursor one vertex clockwise, whereas \(\tau\)
exchanges the labels at the cursor and the next vertex.}
\label{fig:circle-model}
\end{figure}

Words are executed from left to right. A word \emph{realizes} a vertex
permutation $D$ if it moves label $i$ from vertex $i$ to vertex $D(i)$;
its initial and final cursor vertices are specified separately.
We take the values of $p^{-1}$ in $\{0,\ldots,n-1\}$.

\Needspace{8\baselineskip}
Let the initial and final cursor vertices be $0$ and $c\in\Z/n\Z$.
For the configuration to represent $p$, label $i$ must lie $p^{-1}(i)$
places clockwise from vertex $c$, since $p$ maps positions to labels.
Thus the word represents $p$ precisely when it realizes the
\emph{destination map}
\begin{equation}\label{eq:destination}
 D_c(i)=c+p^{-1}(i)\pmod n.
\end{equation}

For a word $w$ and a letter $a\in\{\sigma,\sigma^{-1},\tau\}$,
write $|w|_a$ for the number of occurrences of $a$ in $w$, before any
cancellation. Put
\[
 \sigcount{w}=|w|_\sigma+|w|_{\sigma^{-1}},\qquad
 |w|=\taucount{w}+\sigcount{w}.
\]

To count exchanges, we lift labels and positions periodically to the
integer line.

\begin{definition}[Periodic lifts]
A periodic lift is a bijection $H:\Z\to\Z$ satisfying $H(i+n)=H(i)+n$.
It lifts $D_c$ if $H(i)\equiv D_c(i)\pmod n$, and is \emph{balanced} if
\[
 \sum_{i=0}^{n-1}(H(i)-i)=0.
\]
\end{definition}

Write $X_i$ for the position of integer label $i$, so that
$X_{i+kn}=X_i+kn$. An exchange at cursor
coordinate $J$ swaps positions $J+kn,J+kn+1$ for every $k\in\Z$.
A word realizes $H$ if $X_i=H(i)$ at its end. Such a lift is balanced:
exchanges move labels by opposite unit steps, and rotations do not move
labels. Different words representing the same permutation may have
different lifts. A balanced lift exists for $c=0$: take
$H(i)=p^{-1}(i)$ for $0\le i<n$ and extend periodically.
Unless stated otherwise, sums over labels are taken over one period.

Write $\floor{x}$ and $\ceil{x}$ for the greatest integer not exceeding
$x$ and the least integer not less than $x$, and $\mathbf1_A$ for the
indicator of a condition $A$.

\begin{definition}[Inversions]
An inversion of $H$ is a pair $i<j$ with $H(i)>H(j)$, with pairs
identified under $(i,j)\mapsto(i+kn,j+kn)$. Its inversion number is
\begin{equation}\label{eq:inversions}
 \inv(H)=\sum_{0\le i<j<n}
       \left|\floor{\frac{H(j)-H(i)}n}\right|.
\end{equation}
\end{definition}

For balanced $H$, $\inv(H)$ is its affine Coxeter length
\cite[Proposition 3.1]{BjornerBrenti}.
For fixed residues $i<j$, the summand counts the translates of $j$
whose order relative to $i$ is reversed. The formula also gives
$\inv(H+z)=\inv(H)$ for every integer $z$.

\begin{lemma}[Deleting redundant exchanges]\label{lem:delete}
From any word realizing a balanced lift $F$, pairs of exchange
letters can be deleted until exactly $\inv(F)$ remain. All rotations
and both integer cursor endpoints are unchanged.
\end{lemma}

\begin{proof}
Every inversion class requires an exchange, so at least $\inv(F)$ are needed.
For the reverse bound, draw the lifted label trajectories. If a pair
of strands crosses twice, delete the two crossings and interchange
the continuations between them; perform this operation periodically.
All remaining exchanges stay at the same edges, because their positions
depend only on the cursor. The endpoint of each labelled strand is unchanged.

Repeat until no pair crosses twice. A pair then crosses exactly when
its endpoint order is reversed, leaving the $\inv(F)$ inversion classes.
This is the deletion property \cite[Proposition 1.4.7]{Coxeter}
for the affine Coxeter system \cite[Proposition 3.3]{BjornerBrenti},
applied in this setting in \cite[Section 5.1.2]{LRX}.
\end{proof}

For every realizable balanced lift $H$, the least possible number
of exchanges is therefore $\inv(H)$. It remains to bound $\sigcount{w}$
for a suitable realizing word $w$.

\subsection{Minimizing displacements}\label{sec:lifts}

Changing the final cursor vertex $c$ changes $D_c$ but leaves $p$
fixed. We choose $c$ and a balanced lift simultaneously by the
following minimization.

\begin{definition}[Minimizing lifts]
Among balanced lifts of the maps $D_c$, allowing $c\in\Z/n\Z$ to vary,
choose $F$ minimizing $\sum_i(F(i)-i)^2$. Write
\[
 d_i=F(i)-i,\qquad h=\floor{(n-1)/2},
\]
and let $c$ be the residue for which $F$ lifts $D_c$.
\end{definition}

The minimum exists because the possible values are nonnegative integers.
The following calculation, from \cite[Section 5.1.1 and Lemma 5.1]{LRX},
will also allow us to change the minimizing lift in the equality case.

\begin{lemma}[Displacement bounds and equality]\label{lem:minimum}
For every set $S$ of $j$ indices in one period,
\begin{equation}\label{eq:majorization}
 2\sum_{i\in S}d_i\le j(n-j).
\end{equation}
In particular, $|d_i|\le h<n/2$.
Moreover, the displacements
\begin{equation}\label{eq:phase-change}
 d'_i=d_i+j-n\mathbf1_{\{i\in S\}}
\end{equation}
give a minimizing lift of $D_{c+j}$ exactly
when equality holds in \eqref{eq:majorization}.
\end{lemma}
\begin{proof}
The displacements in \eqref{eq:phase-change} are balanced and have
the required residues, and
\[
 \sum_i(d'_i)^2-\sum_i d_i^2
       =n\left(j(n-j)-2\sum_{i\in S}d_i\right).
\]
Minimality makes this difference nonnegative; it vanishes exactly
when the new lift is also minimizing.
Apply the inequality to a singleton and its complement to obtain
the bound on $d_i$.
\end{proof}

Define the \emph{shifted lift} and its displacements by
\begin{equation}\label{eq:shift}
 \widehat F(i)=F(i)+1,\qquad e_i=d_i+1.
\end{equation}
Then
\begin{equation}\label{eq:shift-bounds}
 \sum_i e_i=n,\qquad \inv(\widehat F)=\inv(F),\qquad -(h-1)\le e_i\le h+1<n.
\end{equation}
\section{Constructing words}\label{sec:construction}

We construct words realizing $F$ with prescribed initial and final
cursor vertices, and bound their number of rotations in terms of the
displacements of $\widehat F$. Lemma~\ref{lem:route} gives the length estimate
used in Section~\ref{sec:upper}.

\subsection{Realizing periodic lifts}\label{sec:cycles}

\begin{definition}[Arrows, winding, and reachability]
For a periodic lift $H$ with $|H(i)-i|<n$, its arrow from $i$ is the
integer segment from $i$ to $H(i)$, projected to the circle and including
its endpoints. Positive displacements run clockwise. Put
\[
 \Delta(H)=\sum_i|H(i)-i|.
\]
The crossing count $\lambda_H(a)$ is the number of arrows crossing
the edge $\{a,a+1\}$, in either direction; thus
$\Delta(H)=\sum_a\lambda_H(a)$.
The winding number $\omega(B)$ of a cycle $B$ of $H\bmod n$ and
the \emph{total winding} $\omega$ are defined by
\[
 \omega(B)=\frac1n\sum_{i\in B}(H(i)-i),\qquad
 \omega=\sum_B\omega(B).
\]
We identify a cycle with its vertex set when summing over it. A cycle
is nontrivial if it has at least two vertices. It \emph{reaches} another
if there is a chain of nontrivial cycles in which an arrow of each
meets a vertex of the next; a chain of length zero is allowed.
\end{definition}

\begin{lemma}[Winding and reachability]\label{lem:winding}
Let $H$ be a periodic lift with $|H(i)-i|<n$ and total winding $\omega$.
Every cycle has integer winding. At every edge, the number of clockwise
crossings minus the number of counterclockwise crossings is $\omega$.
A cycle of nonzero winding reaches every nontrivial cycle; such a
cycle exists whenever $\omega\ne0$.
\end{lemma}
\begin{proof}
Each cycle closes modulo $n$, so its displacement sum is a multiple of $n$.
The signed crossing count is constant: at each vertex one arrow starts
and one ends. Its sum over the $n$ edges is $n\omega$, so its value
is $\omega$. Applying the same argument to a single cycle shows that
nonzero winding forces its arrows to cross every edge and hence meet
every vertex. Finally, if $\omega=\sum_B\omega(B)\ne0$, some cycle
has nonzero winding.
\end{proof}

For $\widehat F$, whose total winding is one, Lemma~\ref{lem:winding} supplies
the starting cycle in the next lemma, which realizes $\widehat F-1=F$.
The following construction extends \cite[Lemma 5.5]{LRX}
to periodic lifts of arbitrary total winding.

\begin{lemma}[Realization of a periodic lift]\label{lem:realize}
Let $H$ be a periodic lift with $|H(i)-i|<n$ and total winding $\omega$.
Suppose a nontrivial cycle $B_0$ reaches every nontrivial cycle.
For an integer $v$ whose residue belongs to $B_0$ and $a\in\{v-1,v\}$,
there is a word $w$ realizing $H-\omega$ with
\begin{equation}\label{eq:realize}
 J_{\rm start}=a,\qquad J_{\rm end}=a+(n-1)\omega,
 \qquad \sigcount{w}=\Delta(H)-\lambda_H(a).
\end{equation}
Its final cursor vertex is $a-\omega\pmod n$.
\end{lemma}

For the proof of Lemma~\ref{lem:realize}, we introduce coordinates
that identify the two endpoints of each edge at which $\tau$ acts.

\begin{definition}[Contracted coordinates]
Put $M=n-1$. At integer cursor coordinate $J$, define
\begin{equation}\label{eq:contract}
 f_J(x)=x-\ceil{\frac{x-J}{n}},\qquad y_i=f_J(X_i).
\end{equation}
The coordinates $y_i$ are integers and satisfy $y_{i+n}=y_i+M$.
Call the label at the cursor the \emph{buffer}; the other labels
are \emph{passive}.
\end{definition}

\begin{lemma}[Coordinate changes]\label{lem:coordinates}
The map $f_J$ contracts the edges $\{J+kn,J+kn+1\}$ and preserves
all other unit lengths. The contracted coordinates of the passive
labels in one period have distinct residues modulo $M$; the unique passive label whose contracted coordinate is congruent
to $J$ modulo $M$ is immediately clockwise from the buffer.

An exchange preserves $J$ and every $y_i$, and makes this passive
label the buffer. If $b$ is the buffer and $U=\tau\sigma$, then
\begin{equation}\label{eq:buffer-actions}
 U:(J,y_b)\mapsto(J+1,y_b+1),\qquad
 U^{-1}:(J,y_b)\mapsto(J-1,y_b-1),
\end{equation}
with all other contracted coordinates unchanged. Both words keep $b$
as buffer. Consequently, every word segment $u$ satisfies
\begin{equation}\label{eq:variation}
 \sigcount{u}\ge\sum_{i=0}^{n-1}|y_i^{\rm end}-y_i^{\rm start}|,
\end{equation}
where the two coordinate states are taken at the endpoints of $u$.
\end{lemma}
\begin{proof}
For integer $x$, the difference $f_J(x+1)-f_J(x)$ is zero when
$x\equiv J\pmod n$ and one otherwise. The passive positions
$J+1,\ldots,J+n-1$ map to the consecutive integers
$J,\ldots,J+M-1$, proving the first assertions and the effect of an exchange.
The formulas for $U$ and $U^{-1}=\sigma^{-1}\tau$ follow by substitution
in \eqref{eq:contract}. Since $\sigma=\tau U$ and
$\sigma^{-1}=U^{-1}\tau$, each rotation changes one coordinate per
period by one. Summing these changes proves \eqref{eq:variation}.
\end{proof}

\begin{definition}[Recursive traversal]
Fix a periodic lift $H$ with $|H(i)-i|<n$ and a nontrivial cycle
$B_0$ containing vertex $0$. Start with $J=0$, $X_i=i$, and buffer $0$,
and put
\[
 t_i=f_0(H(i))-f_0(i).
\]
Construct a word recursively, starting with $B_0$.
Mark each cycle as started when it is entered. Traverse its labels
in their cyclic order under $H\bmod n$. For each label $i$, execute
$U^{t_i}$, inserting $\tau$ between successive labels. After the
last label, apply one $\tau$ if the cycle was inserted, and none
if it is $B_0$. This closing exchange restores the incoming buffer.

At the start of each arrow traversal and after every completed
$U$ or $U^{-1}$ step, inspect the passive label whose contracted
coordinate is congruent to $J$ modulo $M$. If it belongs to an
unstarted nontrivial cycle, apply $\tau$ to enter that cycle,
complete its traversal, including any nested insertions, and
resume the interrupted traversal. Perform the initial inspection
even when $t_i=0$. Inspection adds no letter.
\end{definition}

\begin{lemma}[Insertion invariants]\label{lem:insertions}
The recursive traversal is well-defined. Until label $i$ begins its
arrow traversal, $y_i=f_0(i)$; after it finishes, $y_i=f_0(H(i))$
and this coordinate does not change again. An insertion processing
a collection $\mathcal T$ of cycles restores the same buffer label
on the circle and satisfies
\begin{equation}\label{eq:insertion-invariant}
 \begin{gathered}
 J_{\rm out}-J_{\rm in}=M\sum_{B\in\mathcal T}\omega(B),\\
 y_i^{\rm out}=y_i^{\rm in}
 \quad\text{if }i\bmod n\notin\bigcup_{B\in\mathcal T}B.
 \end{gathered}
\end{equation}
\end{lemma}
\begin{proof}
No cycle is started twice. Since there are finitely many cycles,
the recursion terminates.
For every cycle $B$, periodicity gives
$\sum_{i\in B}t_i=M\omega(B)$. First consider an insertion without
nested insertions. Equation~\eqref{eq:buffer-actions} moves label $i$
from $f_0(i)$ to $f_0(H(i))$. At a nonclosing step, the next label
has this contracted residue, so $\tau$ selects it. The incoming
buffer remains passive with unchanged coordinate. Since $J$ changes
by $M\omega(B)$, its residue modulo $M$ returns to its initial value;
the final $\tau$ therefore restores that buffer.

Induct on the depth of insertion. A completed nested insertion restores
the current buffer, preserves its coordinate, and changes $J$ by a
multiple of $M$. The interrupted traversal resumes with the same
coordinate and the same moves remaining. Adding the changes of $J$
gives \eqref{eq:insertion-invariant}; the coordinate identities follow
as in the base case. This also applies to $B_0$, except that its
final transfer is omitted.
\end{proof}

\begin{lemma}[Completion of the traversal]\label{lem:traversal}
If $B_0$ reaches every nontrivial cycle, the recursive traversal
processes all of them and ends with
\begin{equation}\label{eq:service-end}
 J=M\omega,\qquad y_i=f_0(H(i))\quad\text{for every }i.
\end{equation}
The final buffer is the predecessor of $0$ in $B_0$.
\end{lemma}
\begin{proof}
Since $f_0(x+1)-f_0(x)\in\{0,1\}$, the contracted image of an arrow
contains every integer between its endpoints. By
Lemma~\ref{lem:insertions}, an unstarted cycle still occupies its initial
contracted coordinates. If an arrow meets one of its vertices, the
inspection rule therefore encounters it. The collapsed pair $0,1$
causes no exception: vertex $0$ belongs to the started root cycle,
and label $1$ is inspected initially. If a nontrivial cycle remained
unstarted, the first such cycle on a chain from $B_0$ would have been
encountered during its predecessor's traversal. This is impossible.

Summing the traversals and applying Lemma~\ref{lem:insertions} gives
\eqref{eq:service-end}. Fixed labels have $H(i)=i$ and never move in
contracted coordinates. The omitted closing transfer of $B_0$ leaves
its last label as buffer.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:realize}]
Translate $v$ to $0$ and first take $a=0$. Apply the recursive traversal.
Lemma~\ref{lem:traversal} gives \eqref{eq:service-end}, and
\[
 f_{M\omega}(x-\omega)
 =x-\omega-\ceil{\frac{x-n\omega}{n}}=f_0(x).
\]
To recover the positions, note that $f_J$ is injective on $J+n\Z$
and bijective from its complement onto $\Z$. For the final buffer,
$H(i)$ is a multiple of $n$, so $H(i)-\omega\in M\omega+n\Z$.
For every other label the candidate position lies in the complement.
These two restrictions of $f_{M\omega}$ and \eqref{eq:service-end}
therefore give $X_i=H(i)-\omega$ for every integer label.

Every arrow is traversed once. Each $U^{\pm1}$ uses one rotation,
and contracting the starting edge removes one unit from each arrow
crossing it. Since an arrow is shorter than $n$,
\[
 \sigcount{w}=\sum_i|t_i|=\Delta(H)-\lambda_H(0).
\]
For $a=v-1$, reflect the circle: edge indices change by
$a\mapsto-a-1$ and winding changes sign. Reflecting the construction
back gives the same endpoint and rotation formulas.
\end{proof}

\subsection{Combining realizing words}\label{sec:combination}

Applied to $\widehat F$, Lemma~\ref{lem:realize} realizes $F$ with cursor
vertices $a,a-1$. To obtain a word representing $p$, we need endpoints
$0,c$, as in \eqref{eq:destination}. We now combine these words with
rotations to prescribe both endpoints.

\begin{definition}[The set $P$ and its gaps]
Choose a cycle of $\widehat F\bmod n$ with nonzero winding, and let $P$ be the
union of all cycles reaching it. A gap of $P$ is the open cyclic
interval between consecutive vertices of $P$. Its size is its number
of interior vertices; a gap of size $b$ has width $b+1$ edges.
Write $\lambda_P$ for the crossing count of arrows starting in $P$,
and $\lambda_B$ for that of a cycle $B$ outside $P$.
\end{definition}

\begin{lemma}[Starting cycles and gaps]\label{lem:starting-cycles}
The set $P$ is independent of the chosen nonzero-winding cycle.
Every cycle in $P$ reaches all nontrivial cycles, and
\begin{equation}\label{eq:P}
 \sum_{i\in P}e_i=n.
\end{equation}
Every cycle outside $P$, together with all its arrows, lies in one
gap of $P$. These gaps are invariant, and their cycles have winding zero.
For every $a\in\Z/n\Z$,
\begin{equation}\label{eq:cross-parity}
 \lambda_P(a)\in\{1,3,5,\ldots\},\qquad
 \lambda_B(a)\in\{0,2,4,\ldots\}.
\end{equation}
\end{lemma}

\begin{proof}
This is the cycle organization of \cite[Lemma 5.3]{LRX}.
Nonzero-winding cycles reach every nontrivial cycle and hence one another.
Thus the choice does not affect $P$, and every cycle in $P$ reaches
all nontrivial cycles. All cycles of nonzero winding belong to $P$,
so its total displacement is the full sum $n$.

An arrow from outside $P$ cannot meet $P$: its cycle would then
reach the chosen cycle. Each remaining cycle and all its arrows
therefore stay in one open gap.
By Lemma~\ref{lem:winding}, the signed crossing counts for $P$ and
for a cycle outside $P$ are respectively one and zero. Their unsigned
counts have the same parity, proving \eqref{eq:cross-parity}.
\end{proof}

Call $a$ the \emph{position} of edge $\{a,a+1\}$, since this is the
cursor vertex at which an exchange acts on it. It is incident to $S$
if $a\in S$ or $a+1\in S$. A cursor walk is a sequence of unit steps
in either direction, and $|\gamma|$ denotes its length.

For a lift of total winding one, Lemma~\ref{lem:realize} changes the
cursor vertex by $-1$. Therefore, to obtain final cursor vertex $t$,
the connecting walk in the next lemma ends at $t+1$.

\begin{lemma}[The route estimate]\label{lem:route}
Let $F$ be the chosen minimizing lift, with shifted lift $\widehat F=F+1$
and vertex set $P$ as above. Fix initial and final cursor vertices
$s,t\in\Z/n\Z$, and select any collection of nontrivial cycles
outside $P$. Let $\gamma$ be a cursor walk of length $|\gamma|$
from $s$ to $t+1$. Suppose it visits an edge position $r_P$
incident to $P$ and, for every selected cycle $B$, an edge position
$r_B$ incident to $B$ with $\lambda_B(r_B)>0$.
Then there is a word $w$ realizing the lift $F$, with initial cursor
vertex $s$, final cursor vertex $t$, exactly $\inv(F)$ exchanges, and
\begin{equation}\label{eq:route}
 |w|\le \inv(F)+\Delta(\widehat F)+|\gamma|-\lambda_P(r_P)
                         -\sum_B\lambda_B(r_B).
\end{equation}
The sum is over the selected cycles.
\end{lemma}

\begin{proof}
We use the combination in \cite[Section 5.3]{LRX}.
Let $\widehat F_0$ agree with the shifted lift $\widehat F$ on $P$ and the
unselected gap cycles, and fix every vertex of the selected cycles,
extending periodically. The lift $\widehat F_0$ has total winding one.
Paths from cycles in $P$ to a nonzero-winding cycle stay in $P$;
that cycle meets every nontrivial cycle of $\widehat F_0\bmod n$. Each selected cycle $B$
has winding zero. Lemma~\ref{lem:realize} therefore gives the following words:
\[
\begin{array}{c|c|c}
 \text{realized map}&\text{cursor vertices}&\text{rotation bound}\\ \hline
 \widehat F_0-1&r_P\longrightarrow r_P-1&\Delta(\widehat F_0)-\lambda_P(r_P)\\[2pt]
 \widehat F\text{ on }B,\ \id\text{ off }B&r_B\longrightarrow r_B&
       \displaystyle\sum_{i\in B}|e_i|-\lambda_B(r_B)
\end{array}
\]
The maps in the second row are extended periodically to $\Z$.
The first bound uses $\lambda_{\widehat F_0}(r_P)\ge\lambda_P(r_P)$.

Choose one insertion visit for each word along $\gamma$; after the
word for $\widehat F_0-1$, translate the remainder of the walk and all later
cycle words by $-1$. The cursor therefore ends at vertex $t$.
If $\rho(i)=i+1$ and $B_-,B_+$ are the products, in the original
coordinates, of the selected cycle maps inserted before and after
the word for $\widehat F_0-1$, then $B_+\widehat F_0B_-=\widehat F$ and the realized map is
\[
 (\rho^{-1}B_+\rho)(\rho^{-1}\widehat F_0)B_-
       =\rho^{-1}\widehat F=F.
\]
The total absolute displacements of $\widehat F_0$ and the selected cycle maps
sum to $\Delta(\widehat F)$, and the
connecting walk uses $|\gamma|$ rotations. Adding these counts and
applying Lemma~\ref{lem:delete} leaves exactly $\inv(F)$ exchanges and
gives \eqref{eq:route}.
\end{proof}

With $s=0$ and $t=c$, the words in Lemma~\ref{lem:route} represent
$p$, by \eqref{eq:destination}. We next use this estimate to obtain
$\ell(p)\le N$.

\section{The upper bound}\label{sec:upper}

The words constructed in Lemma~\ref{lem:route} have
$|w|=\inv(F)+\sigcount{w}$. We now estimate these two terms.

\subsection{Exchange and displacement bounds}\label{sec:counts}

Write $\Delta=\Delta(\widehat F)$, and put
\[
 m=\floor{n/2},\qquad Q=\floor{n^2/4}.
\]
Then $N=2Q-m$. Let $a,b$ count the positive and negative displacements $e_i$, and
let $a_P,b_P$ be their counts on $P$. Let $q$ be the number of
nontrivial cycles outside $P$. Define
\begin{equation}\label{eq:signs}
 z=\min(a-1,b+1),\qquad \kappa=\min(a_P-1,b_P+1).
\end{equation}
\begin{lemma}[Sign counts and displacement sums]\label{lem:displacement}
We have
\begin{equation}\label{eq:sign-relations}
 \kappa\ge1,\qquad z\ge\kappa+q,\qquad a+b\ge2z.
\end{equation}
For $S\subseteq\Z/n\Z$ with $\sum_{i\in S}e_i=n$, write
$\Delta_S=\sum_{i\in S}|e_i|$, and let $a_S,b_S$ count its positive
and negative displacements. Then
\begin{equation}\label{eq:subset}
 \Delta_S-1\le
 \min\{(a_S-1)(n-a_S+1),(b_S+1)(n-b_S-1)\}.
\end{equation}
In particular,
\begin{equation}\label{eq:displacement-bound}
 \Delta\le z(n-z)+1\le Q+1.
\end{equation}
\end{lemma}
\begin{proof}
Each nontrivial cycle outside $P$ has both signs, so
$a\ge a_P+q$ and $b\ge b_P+q$. Since $\sum_{i\in P}e_i=n$ and
$e_i<n$, we have $a_P\ge2$. These facts and \eqref{eq:signs} give
\eqref{eq:sign-relations}.

The original displacements satisfy
\[
 \sum_{\substack{i\in S\\e_i>0}}d_i
   =\frac{\Delta_S+n}{2}-a_S,\qquad
 -\sum_{\substack{i\in S\\e_i<0}}d_i
   =\frac{\Delta_S-n}{2}+b_S.
\]
Apply \eqref{eq:majorization} to the first set and to the complement
of the second, using balance. This proves \eqref{eq:subset}.
For the full set, the smaller of the two quadratic expressions is
$z(n-z)$, since $(a-1)+(b+1)\le n$. This gives
\eqref{eq:displacement-bound}.
\end{proof}

The next two lemmas adapt the reduction and graph arguments of
\cite[Section 5.1.3 and Lemma 5.4]{LRX} to the shifted lift.
For finite permutations, the related bound is the inequality of
Diaconis and Graham \cite[Theorem 2]{DiaconisGraham}.

\begin{lemma}[Reduction to a positive cycle]\label{lem:reduction}
Starting from $\widehat F$, there is a sequence of $k$ transpositions of the
images of consecutive nonfixed vertices, preserving the sum and displacement
bounds in \eqref{eq:shift-bounds} and never making a fixed vertex nonfixed.
The terminal lift has one nontrivial cycle, with $r$ vertices and
only positive displacements, and
\begin{equation}\label{eq:reduction}
 \Delta-\inv(F)=k+r.
\end{equation}
\end{lemma}
\begin{proof}
While a negative displacement remains, the positive total $n$ ensures
consecutive nonfixed vertices $u,v=u+g$ with displacements
$\alpha>0$ and $-\beta<0$. The intervening vertices are fixed, so
injectivity gives $\alpha,\beta\ge g$ and $g\le\beta\le h-1<n/2$.
Swapping the images of $u,v$ replaces these displacements by
$g-\beta,\alpha-g$ and decreases the total absolute displacement by $2g$.
To compute the change in the inversion number, factor this swap of entries into
adjacent transpositions at
\[
 u,u+1,\ldots,v-1,v-2,\ldots,u.
\]
Every swapped pair is decreasing, so the inversion number drops by $2g-1$.
The displacement bounds and all fixed vertices are preserved.
Since the total absolute displacement decreases, the process terminates.

At termination every nontrivial cycle has positive winding, and their
windings sum to one. Thus there is one such cycle, going once around
its $r$ vertices, and the terminal lift $H$ has $\Delta(H)=n$.
The map $H-1$ preserves each interval between consecutive cycle vertices;
on an interval of size $g$ it is a cyclic shift with $g-1$ inversions.
There are no inversions between these intervals, and their sizes sum to $n$.
Thus $\inv(H)=\inv(H-1)=n-r$.
Summing the decreases gives
$\Delta-\inv(F)=n-(n-r)+k=k+r$, proving \eqref{eq:reduction}.
\end{proof}

\begin{lemma}[Inversions and displacement]\label{lem:exchange-saving}
The minimizing and shifted lifts satisfy
\begin{equation}\label{eq:exchange-saving}
 \Delta-\inv(F)\ge a+b-q.
\end{equation}
\end{lemma}
\begin{proof}
On the original $a+b$ nonfixed vertices, join the two source vertices
of each of the $k$ swaps in Lemma~\ref{lem:reduction}, and add the $r$
edges of its terminal cycle. The chords of this multigraph do not cross: a reduction
joins consecutive nonfixed vertices, and no intervening vertex can be
an endpoint later. The terminal cycle joins consecutive surviving vertices.

Let $V_0$ be the component containing the terminal cycle, and let $q_0$
count the others. Distinct components cannot alternate on the circle, so each
other component lies in a gap of $V_0$. Such a gap has width at most
$h+1$, since $V_0$ contains the terminal cycle. Every recorded
transposition and the terminal map preserve the components, hence so does $\widehat F$.
Every vertex of the graph is nonfixed for the original permutation,
so each invariant component contains a nontrivial cycle.

Two vertices in an open gap have linear distance at most $h-1$;
any other integer displacement between them has magnitude at least $n-h+1>h+1$.
Thus \eqref{eq:shift-bounds} forces their arrows to stay in the gap.
They cannot reach $V_0$. Every cycle in $P$ reaches a nontrivial
cycle in $V_0$, so $P\subseteq V_0$.
Each other component contains a nontrivial cycle outside $P$, hence $q_0\le q$.

Deleting one edge of the terminal cycle preserves every component,
so $k+r-1\ge(a+b)-(q_0+1)$. Together with \eqref{eq:reduction},
this gives \eqref{eq:exchange-saving}.
\end{proof}

\begin{corollary}[Inversion bound]\label{lem:counts}
We have $\inv(F)\le Q-m+1-\kappa$.
\end{corollary}
\begin{proof}
Lemmas~\ref{lem:displacement} and~\ref{lem:exchange-saving} give
\begin{equation}\label{eq:C-chain}
 \begin{aligned}
 \inv(F)&\le\Delta-a-b+q\\
  &\le1+z(n-z)-2z+q\\
  &\le1+z(n-z-1)-\kappa\le Q-m+1-\kappa,
 \end{aligned}
\end{equation}
using \eqref{eq:sign-relations} and
$\max_{z\in\Z}z(n-z-1)=Q-m$.
\end{proof}

\subsection{Words for invariant intervals}\label{sec:interval-words}

Write $\delta(x,y)=\min_{k\in\Z}|x-y+kn|$ for circular distance.
For a permutation of a linearly ordered interval, its inversion number
counts pairs $i<j$ whose images occur in reverse order.
The next construction will be used both for small invariant intervals
and for circular reflections.

\begin{lemma}[Two invariant intervals]\label{lem:two-intervals}
Suppose $D$ preserves the intervals $[0,a)$ and $[a,n)$, where
$a\ge2$ and $b=n-a\ge2$. Let $I$ be the sum of its two inversion numbers and put
\[
 R_0=\binom a2+\binom b2,\qquad
 A_0=\floor{(a-2)/2},\quad A_1=\floor{(a-1)/2},
\]
\[
 B_0=a+\floor{(b-2)/2},\qquad B_1=a+\floor{(b-1)/2}.
\]
For each of the cursor endpoint pairs
\begin{equation}\label{eq:interval-endpoints}
 (A_1,B_0),\quad(B_0,A_1),\quad(A_0,B_1),\quad(B_1,A_0),
\end{equation}
there is a word realizing $D$ with $I$ exchanges and $R_0$ rotations.
For arbitrary cursor vertices $s,t$, there is a word of length at most
$I+R_0+m$.
\end{lemma}
\begin{proof}
\emph{One interval.}
Use the sorting construction of \cite[Lemma 5.12]{LRX}.
On $[u,v]$, compare adjacent labels at the cursor positions
\begin{equation}\label{eq:sweeps}
 W[u,v]=(u,u+1,\ldots,v-1)(v-2,\ldots,u)W[u+1,v-1],
\end{equation}
with $W[u,v]$ empty for $u\ge v$, exchanging only decreasing pairs.
The two sweeps place the maximum at $v$ and the minimum at $u$;
induction sorts the interval. There are $\binom{v-u+1}{2}$ comparisons
at consecutive cursor positions, from an outermost internal edge to a
middle edge. Thus the rotation count is one less, and the exchange
count is the inversion number.

\emph{Two intervals.}
Reflection gives the other direction. To sort from a middle edge to
an outermost edge, sort the inverse permutation and invert the resulting
word. This reverses the endpoints and preserves both counts.
Sort the first interval from its middle to a boundary, then the second
from that boundary to its middle. Their boundary internal edges are two
steps apart, giving $R_0$ rotations in total. The two boundaries and
two orders give \eqref{eq:interval-endpoints}. Apply this to $D^{-1}$
and invert the word to realize $D$; the endpoint list is closed under
reversal, and the inversion count is $I$.

\emph{Prescribed endpoints.}
The additional rotations are at most
$\min_{(u,v)}[\delta(s,u)+\delta(v,t)]$, over the pairs in
\eqref{eq:interval-endpoints}. For even $n$, $B_i=A_i+m$, so their
mean is $m$. For odd $n$, one interval has a single middle edge $A$
and the other has middle edges $A+m,A+m+1$. The identity
\[
 \min\{\delta(x,A+m),\delta(x,A+m+1)\}=m-\delta(x,A)
\]
makes the minimum $m-|\delta(s,A)-\delta(t,A)|\le m$.
\end{proof}

\begin{lemma}[Small invariant intervals]\label{lem:blocks}
Suppose the vertices are partitioned into $D$-invariant cyclic intervals,
each of size at most $\ceil{n/2}$. For any initial and final cursor
vertices $s,t\in\Z/n\Z$, there is a word realizing $D$ with these
cursor endpoints and length at most $N$.
If $D$ is not a circular reflection, the length is at most $N-1$.
\end{lemma}
\begin{proof}
The bound $N$ is \cite[Lemma 5.12]{LRX}. We include the proof to
identify the equality case.
Let $L$ be the largest interval size. For $L=1$, $D=\id$, and
$\delta(s,t)\le m<N$ rotations suffice. Otherwise translate a largest
interval to $[0,L)$ and apply Lemma~\ref{lem:two-intervals} to it and its complement,
obtaining length at most $I+N-L(n-L)+m$.

There are no inversions between the original intervals. Writing their
sizes as $l_j$, for $2\le L\le m$ we have
\[
 I\le\sum_j\binom{l_j}{2}\le\frac{n(L-1)}2\le L(n-L)-m.
\]
The last difference is $L(n/2-L)+(n/2-m)\ge0$, so the length is at
most $N$. Equality forces $n=2m$, $L=m$, and every original interval
to have size $m$ and to be reversed. There are therefore exactly two.

The remaining case is $n=2m+1$, $L=m+1$. Here
$I\le\binom{m+1}{2}+\binom m2=m^2$, again giving $N$.
Equality requires the complement to be one interval of size $m$,
and both intervals to be reversed. In either case their endpoint
sums differ by $n$, so $D$ is a circular reflection.
\end{proof}

\begin{corollary}[The case $\kappa=1$]\label{lem:ell-one}
We have $\kappa=1$ if and only if $\lambda_P(a)=1$ at every edge position $a$.
In this case $D_c$ preserves a partition of the vertices into cyclic
intervals of size at most $\lceil n/2\rceil$. Consequently,
$\ell(p)\le N$, with $\ell(p)\le N-1$ if $p$ is not a reflection.
\end{corollary}

\begin{proof}
For $\kappa=1$, \eqref{eq:subset} and \eqref{eq:P} give
$\Delta_P=n$. All arrows in $P$ are therefore positive and
$\lambda_P=1$ at every edge. Conversely, $\lambda_P=1$ excludes
negative arrows, so $b_P=0$ and $\kappa=1$.
In this case $P$ is a single positive cycle. List its $r$ vertices as
$v_j$, in cyclic order, with $v_{j+r}=v_j+n$. Then
$\widehat F(v_j)=v_{j+1}$ and all other cycles lie in its gaps. Hence
\[
 F=\widehat F-1\quad\hbox{preserves each interval }[v_j,v_{j+1}).
\]
Its size is $e_{v_j}\le h+1\le\lceil n/2\rceil$.
Apply Lemma~\ref{lem:blocks} with initial and final cursor vertices $0,c$.
The vertex map $D_c$ is a reflection exactly when $p$ is, so the
strict bound follows for nonreflections.
\end{proof}

\subsection{Estimates on a linear interval}\label{sec:interval}

The restriction of $\widehat F$ to a gap of $P$ is a permutation of a linearly
ordered interval. Leaving a gap requires extra rotations. The first
estimate below compensates for them by smaller displacement inside the
gap; the second bounds displacement from the sign counts.

\begin{definition}[Interval crossings]
Let $\pi$ permute $\{1,\ldots,b\}$ and write
$\Delta(\pi)=\sum_i|\pi(i)-i|$. Cut $j$ separates the first $j$
positions from the rest, with boundary cuts $0,b$. Put
\[
 a_j=\#\{i:i\le j<\pi(i)\},
\]
the number of arrows crossing cut $j$ from left to right.
For endpoint cuts $0\le x\le y\le b$, define
\begin{equation}\label{eq:K}
 \alpha=\max_{0\le j\le y}a_j,\qquad
 \beta=\max_{x\le j\le b}a_j,\qquad
 K=\max\{0,\min(x+y-2\alpha,\,2b-x-y-2\beta)\}.
\end{equation}
\end{definition}
The walks through boundary cuts $0$ and $b$ have lengths $x+y$
and $2b-x-y$; the terms $2\alpha,2\beta$ are the crossing counts
subtracted in Lemma~\ref{lem:route}. For a gap of $P$,
Lemma~\ref{lem:leaving-gap} will supply a word $w$ with
$\sigcount{w}-\Delta\le K-1$.

\begin{lemma}[Displacement and crossing counts]\label{lem:interval}
For every $\pi$ and endpoint pair, $0\le K\le b$ and
\begin{equation}\label{eq:interval}
 2\Delta(\pi)+K^2\le b^2.
\end{equation}
\end{lemma}
\begin{proof}
This is a variant of \cite[Lemma 5.7]{LRX}, using maxima of total
crossing counts. The bound $0\le K\le b$ follows from \eqref{eq:K}.
Bijectivity gives equal crossing counts in both directions, and
\[
 a_0=a_b=0,\qquad a_j\ge0,\qquad |a_{j+1}-a_j|\le1.
\]
Linearly interpolate $a_j$ to a $1$-Lipschitz function $a(t)$.
Then $\int_0^b a(t)\,dt=\Delta(\pi)/2$ and
$a(t)\le\min(t,b-t)$. For $K=0$ this proves the assertion.
Otherwise reflect so that $x+y\le b$. Equation~\eqref{eq:K} gives
\[
 2\alpha\le x+y-K,\qquad 2\beta\le2b-x-y-K,
 \qquad \alpha+\beta\le b-K.
\]
For $0\le t\le b/2$, if $t\le y$, then $b-t\ge x$, so
$a(t)+a(b-t)\le\alpha+\beta\le b-K$. If $t>y$, Lipschitz continuity gives
\[
 a(t)+a(b-t)\le2a(y)+b-2y\le b-K+x-y\le b-K.
\]
By symmetry,
\[
 \Delta(\pi)\le\int_0^b\min\{2t,2(b-t),b-K\}\,dt
                 =\frac{b^2-K^2}{2}.
\]
The integrand cuts off a triangle of area $K^2/2$ from the triangle
of area $b^2/2$.
\end{proof}

\begin{lemma}[Prescribed sign counts]\label{lem:signs}
If $z$ is the smaller sign count of $\pi(i)-i$, then
\begin{equation}\label{eq:linear}
 \Delta(\pi)\le2z(b-z).
\end{equation}
Equality requires the sources of the less numerous sign to be the
lowest $z$ positions and the targets the highest $z$, or the reverse
for negative displacements.
\end{lemma}
\begin{proof}
As in \cite[proof of Lemma 5.6]{LRX}, reflect so that there are $z$
positive arrows. Their distinct sources and targets give
\[
 \frac{\Delta(\pi)}2
 \le\sum_{j=b-z+1}^b j-\sum_{j=1}^z j=z(b-z),
\]
with precisely the stated equality condition.
\end{proof}

\subsection{Completing the upper bound}\label{sec:routes}

By Corollary~\ref{lem:ell-one}, it remains to consider $\kappa\ge2$;
then $\max\lambda_P\ge3$. Fix initial and final cursor vertices $s,t$.
The route in Lemma~\ref{lem:route} runs from $s$ to $t+1$.
Either both complementary arcs meet an edge position incident to $P$,
or the endpoints lie inside a single gap and one arc avoids $P$.
Both arcs include their endpoint positions. When the endpoints coincide,
the two arcs mean the constant walk and the full circuit.

\subsubsection{Complementary arcs}

\begin{lemma}[Complementary arcs]\label{lem:arcs}
Suppose $\kappa\ge2$. If both complementary arcs from $s$ to $t+1$ contain an edge
position incident to $P$, there is a word $w$ realizing $F$ with
initial and final cursor vertices $s,t$, exactly $\inv(F)$ exchanges, and
\begin{equation}\label{eq:arc}
 \sigcount{w}-\Delta\le m-q-2-\frac{\lambda_{\widehat F}(s)-1}{2},\qquad
 \inv(F)+\sigcount{w}\le N-\frac{\lambda_{\widehat F}(s)-1}{2}.
\end{equation}
The same estimates hold with $t+1$ in place of $s$.
\end{lemma}

\begin{proof}
Use the complementary-arc argument of \cite[Section 5.5.1]{LRX}.
The crossing count $\lambda_P$ changes only at vertices of $P$.
Since each arc meets an incident edge position, every value of
$\lambda_P$ on either arc is attained at an edge incident to $P$
on that arc. Choose such an edge maximizing $\lambda_P$ on each arc.
Both maxima are at least $\lambda_P(s)$, and one is a global maximum,
at least three. Their sum is at least $3+\lambda_P(s)$.

For each gap cycle $B$, maximize $\lambda_B$ over incident edges,
using zero if there are none. If $\lambda_B(s)>0$, follow the arc
towards $P$, where this count is zero: just before its first change,
an incident edge has value $\lambda_B(s)$. Thus both arc maxima
are at least $\lambda_B(s)$, and one contains a global maximum,
at least two. Their sum is at least $2+\lambda_B(s)$.

The total subtraction in \eqref{eq:route}, summed over the two arcs,
is at least $3+2q+\lambda_{\widehat F}(s)$. Their lengths sum to $n$.
Averaging and rounding down, since $\lambda_{\widehat F}(s)$ is odd, gives the
rotation bound. Lemmas~\ref{lem:exchange-saving} and~\ref{lem:displacement} then give
\begin{equation}\label{eq:arc-chain}
 \begin{aligned}
 \inv(F)+\sigcount{w}
 &\le2\Delta-a-b+m-2-\frac{\lambda_{\widehat F}(s)-1}{2}\\
 &\le2z(n-z-1)+m-\frac{\lambda_{\widehat F}(s)-1}{2}\\
 &\le N-\frac{\lambda_{\widehat F}(s)-1}{2}.
 \end{aligned}
\end{equation}
Both arcs also contain $t+1$, so the same argument proves the last assertion.
\end{proof}

\subsubsection{A single gap}

Let the gaps of $P$ have sizes $b_j$, with largest size $B$, and put
$\Delta_j=\sum_{i\text{ in gap }j}|e_i|$ and
$\Delta_P=\sum_{i\in P}|e_i|$. Since $|P|\ge2\kappa$ and a positive
arrow of $P$ crosses each gap,
\begin{equation}\label{eq:gapsizes}
 \sum_jb_j\le n-2\kappa,\qquad B\le h.
\end{equation}
Apply Lemma~\ref{lem:route} to the two walks through the boundary
cuts of the gap.

\begin{lemma}[Leaving a gap]\label{lem:leaving-gap}
Suppose $s,t+1$ lie in one gap. Define $K$ by \eqref{eq:K}, using
their local cut coordinates in either order. There is a word $w$ realizing
$F$ with cursor vertices $s,t$, exactly $\inv(F)$ exchanges, and
\begin{equation}\label{eq:gap-route}
 \sigcount{w}-\Delta\le K-1.
\end{equation}
\end{lemma}
\begin{proof}
We adapt the boundary-walk estimate of
\cite[Section 5.5.1, equation (5.14)]{LRX}.
Choose $j\in[0,y]$ with $a_j=\alpha$. For each cycle crossing $j$,
its first incident edge to the left has the same crossing count and
lies on the left-boundary walk. Such an edge exists because the count
is zero at the boundary. Summing gives subtraction $2\alpha$ in
\eqref{eq:route}, and the boundary contributes at least one from $P$.
The analogous right-boundary walk gives subtraction $2\beta+1$.
Choosing the better walk yields
\[
 \sigcount{w}-\Delta\le\min\{x+y-2\alpha,\,2b-x-y-2\beta\}-1\le K-1.\qedhere
\]
\end{proof}

The next two lemmas adapt the comparison of displacement bounds
in \cite[Section 5.5.2]{LRX} to the shifted lift $\widehat F$.

\begin{lemma}[Displacement on $P$]\label{lem:P-displacement}
Cut inside a largest gap, delete its $B$ interior vertices, and order
the remaining $n-B$ positions linearly. Let $\Delta_P^{\rm lin}$ be
the total absolute displacement of the permutation induced on $P$,
fixing the other remaining vertices. Then
\[
 \Delta_P^{\rm lin}\le2\kappa(n-B-\kappa),\qquad
 \Delta_P-\Delta_P^{\rm lin}\le1.
\]
Equality in the second bound requires exactly one positive arrow
and no negative arrow of $P$ to cross the cut. Moreover,
\begin{equation}\label{eq:P-major}
 \Delta_P\le\kappa(n-\kappa)+1,
\end{equation}
\begin{equation}\label{eq:P-linear}
 \Delta_P\le2\kappa(n-B-\kappa)+1.
\end{equation}
For even $n$, the last bound improves by one.
\end{lemma}
\begin{proof}
Equation~\eqref{eq:subset}, applied to $P$, gives \eqref{eq:P-major}.
Let $U_+,U_-$ be the source sets of the positive and negative arrows
of $P$ crossing the cut, with sizes $u_+,u_-$. Cutting changes their
displacements to $e_i-n$ and $e_i+n$, respectively. No resulting
arrow crosses the deleted gap, so deleting its vertices does not
alter these lengths. The new signed sum is zero, so $u_+-u_-=1$.
The new sign counts are therefore
$a_P-1,b_P+1$, whose minimum is $\kappa$. Lemma~\ref{lem:signs} gives
$\Delta_P^{\rm lin}\le2\kappa(n-B-\kappa)$. Also,
\begin{equation}\label{eq:cut}
 \begin{aligned}
 \Delta_P-\Delta_P^{\rm lin}
 &=2\sum_{i\in U_+}d_i-2\sum_{i\in U_-}d_i+2-n(u_++u_-)\\
 &\le2-u_+^2-u_-^2\le1,
 \end{aligned}
\end{equation}
by \eqref{eq:majorization} on $U_+$ and the complement of $U_-$.
This proves \eqref{eq:P-linear}; equality in the difference requires
$u_+=1,u_-=0$. Finally,
$\Delta_P\equiv\sum_{i\in P}e_i=n\pmod2$, so for even $n$ the
odd right side can be reduced by one.
\end{proof}

\begin{lemma}[The gap bound]\label{lem:gap}
Suppose $\kappa\ge2$ and the hypotheses of Lemma~\ref{lem:leaving-gap} hold.
Put $E=Q+1-\Delta\ge0$, the deficit in the displacement bound
\eqref{eq:displacement-bound}. Then
\begin{equation}\label{eq:gap}
 K\le E+\kappa-1,\qquad \inv(F)+\sigcount{w}\le N
\end{equation}
for the word $w$ constructed there. If $n$ is even, these improve to
$K\le E+\kappa-2$ and $\inv(F)+\sigcount{w}\le N-1$.
\end{lemma}
\begin{proof}
\emph{A quadratic bound.}
Apply \eqref{eq:interval} in the gap containing the endpoints and
its $K=0$ case in all other gaps. Since
$E=Q+1-\Delta_P-\sum_j\Delta_j$, this gives
\begin{equation}\label{eq:KT}
 K^2\le\sum_j(b_j^2-2\Delta_j)=2E+T,
 \qquad T:=\sum_jb_j^2-2Q-2+2\Delta_P.
\end{equation}
Put $s_0=n-2\kappa$ and $u=\max(2B-s_0,0)$. By \eqref{eq:gapsizes},
$0\le u\le2\kappa$ and
\[
 2\sum_jb_j^2\le s_0^2+u^2.
\]
For $B\le s_0/2$, use $\sum b_j^2\le Bs_0$; otherwise use
$\sum b_j^2\le B^2+(s_0-B)^2$. Combine this with
\eqref{eq:P-major} for $u\le\kappa$ and \eqref{eq:P-linear} for
$u\ge\kappa$. Since $4Q\ge n^2-1$,
\[
 2T\le1+\min\{u^2,(2\kappa-u)^2\}.
\]
Consequently,
\begin{equation}\label{eq:T-bound}
 2T\le\kappa^2+1,\qquad T<\kappa^2\quad(\kappa\ge2).
\end{equation}
\emph{The length estimate.}
Since $E\ge0$ and $\kappa\ge2$,
\[
 K^2\le2E+T<2E+\kappa^2\le(E+\kappa)^2.
\]
Integrality gives $K\le E+\kappa-1$. Lemma~\ref{lem:leaving-gap}
and Corollary~\ref{lem:counts} now yield
\begin{equation}\label{eq:gap-chain}
 \inv(F)+\sigcount{w}\le \inv(F)+\Delta+E+\kappa-2=\inv(F)+Q+\kappa-1\le N.
\end{equation}

\emph{Even $n$.}
Now $4Q=n^2$, and the improved bound in
Lemma~\ref{lem:P-displacement} gives
\[
 2T\le u^2,\qquad 2T\le(2\kappa-u)^2-4\quad(u\ge\kappa).
\]
Use the first inequality for integer $u\le\kappa-1$ and the second
for $u\ge\kappa$. Since $u\le2\kappa$, both give
\[
 2T\le\max\{(\kappa-1)^2,\kappa^2-4\}<2(\kappa-1)^2.
\]
Thus $K^2\le T+2E<(\kappa-1)^2+2E\le(E+\kappa-1)^2$.
Integrality gives $K\le E+\kappa-2$, and
\eqref{eq:gap-chain} yields $\inv(F)+\sigcount{w}\le N-1$.
\end{proof}

\begin{proof}[Proof of the upper bound]
Choose a minimizing lift of $D_c$ and prescribe cursor vertices $0,c$.
If $\kappa=1$, use Corollary~\ref{lem:ell-one}. Otherwise
Lemma~\ref{lem:arcs} or Lemma~\ref{lem:gap} gives a word of length
at most $N$. Its destinations and final cursor vertex satisfy
\eqref{eq:destination}, so it represents $p$.
\end{proof}

\section{The equality case and uniqueness}\label{sec:equality}

We first prove $\ell(p)\le N-1$ for nonreflections. If $\ell(p)=N$,
equality holds throughout the chain of estimates used to construct
a word of length at most $N$. We record these equality conditions
before applying Lemma~\ref{lem:minimum} to change the minimizing lift.
Throughout this section, put $E=Q+1-\Delta$.

\Needspace{17\baselineskip}
\subsection{Equality conditions}

\begin{lemma}[Equality conditions]\label{lem:equality-data}
Consider a minimizing lift with $\kappa\ge2$. Suppose the construction
of Lemma~\ref{lem:arcs} or Lemma~\ref{lem:gap}, with cursor vertices
$0,c$, produces a word $w$ of length $N$ after deleting redundant exchanges. Then
\begin{equation}\label{eq:equality}
 a=z+1,\qquad b=z-1,\qquad
 \Delta=z(n-z)+1,\qquad z(n-z-1)=Q-m.
\end{equation}
In the gap case, $n$ is odd and additionally
\begin{equation}\label{eq:gap-equality}
 z=\kappa+q,\qquad K=E+\kappa-1.
\end{equation}
The possible values of $z,E,a,b$ are
\begin{equation}\label{eq:equality-table}
\begin{array}{c|c|c|c}
 n&z&E&(a,b)\\ \hline
 2m+1&m&0&(m+1,m-1)\\
 2m,\ m\text{ odd}&m&0&(m+1,m-1)\\
 2m,\ m\text{ even}&m-1&1&(m,m-2).
\end{array}
\end{equation}
\end{lemma}

\begin{proof}
\emph{The arc case.}
Equality in \eqref{eq:arc-chain} requires $a+b=2z$ and equality in
the two quadratic bounds. The definition of $z$ then gives
$a=z+1$ and $b=z-1$, proving \eqref{eq:equality}.

\emph{The gap case.}
Lemma~\ref{lem:gap} already excludes even $n$.
Equality in \eqref{eq:gap-chain} forces equality throughout
\eqref{eq:C-chain}, giving \eqref{eq:equality} and $z=\kappa+q$.
The inequalities
\[
 \sigcount{w}-\Delta\le K-1\le E+\kappa-2
\]
must also be equalities, so $K=E+\kappa-1$.

\emph{The table.}
The integer maximizers of $z(n-z-1)$, together with
$\Delta\equiv n\pmod2$, give \eqref{eq:equality-table}.
\end{proof}

\subsection{Choosing the final cursor vertex}

We apply \eqref{eq:phase-change} to the sets of positive and nonnegative
displacements $e_i$. The equality conditions in
Lemma~\ref{lem:equality-data} ensure that both changes preserve the minimum.

\begin{lemma}[Choosing the final cursor vertex]\label{lem:phase}
Let $n\ge5$. If $p$ is a nonreflection with $\ell(p)=N$, then it has
a minimizing lift $F$ whose shifted lift $\widehat F$ satisfies $\kappa\ge2$ and
\begin{equation}\label{eq:chosen}
 e_1=\begin{cases}1-m,&n=2m+1,\\2-m,&n=2m.
 \end{cases}
\end{equation}
In particular, this arrow crosses $\{0,1\}$ negatively and
$\lambda_{\widehat F}(0)\ge3$.
\end{lemma}

\begin{proof}
Corollary~\ref{lem:ell-one} excludes $\kappa=1$ for every minimizing lift.
Thus $\kappa\ge2$, and every upper-bound construction must have length $N$.
Lemma~\ref{lem:equality-data} applies to every minimizing lift.

Let $S_+=\{i:e_i>0\}$ and $S_{\ge0}=\{i:e_i\ge0\}$.
They have sizes $a,n-b$, respectively, and
\[
 2\sum_{S_+}d_i=\Delta+n-2a,\qquad
 2\sum_{S_{\ge0}}d_i=\Delta-n+2b.
\]
Substituting \eqref{eq:equality} shows that both sets give equality
in \eqref{eq:majorization}. Lemma~\ref{lem:minimum} therefore gives
two transformations, increasing $c$ by $a$ and $n-b$.
Both preserve minimality and leave $p$ fixed. By
\eqref{eq:equality-table}, the values of $a$ and $b$ are the same
for every minimizing lift. Applying the two transformations
successively therefore gives
\begin{equation}\label{eq:phase-increments}
 c\longmapsto c+a\longmapsto c+a+n-b\equiv c+2\pmod n.
\end{equation}
Repetition reaches every cursor vertex when $n$ is odd, and every
vertex of the same parity when $n$ is even.

Recall $d_1\equiv c+p^{-1}(1)-1\pmod n$.
For odd $n$, choose $c\equiv1-m-p^{-1}(1)$. The bound $|d_1|\le m$
then gives $d_1=-m$.
For even $n$, the reachable residues of $d_1$ must have parity
$m-1$. Otherwise one of the available even shifts would give
$d_1\equiv m\pmod{2m}$, which has no representative in
$[-m+1,m-1]$. We may therefore choose $d_1=1-m$.
These choices give \eqref{eq:chosen}.
The arrow crosses the initial edge negatively. The signed crossing
count of the full system at this edge is one, so $\lambda_{\widehat F}(0)\ge3$.
\end{proof}

\subsection{Nonreflections}

For the lift of Lemma~\ref{lem:phase}, Lemma~\ref{lem:arcs} gives
$\ell(p)\le N-1$ when both arcs meet $P$. Lemma~\ref{lem:gap} gives
the same bound when $n$ is even. It remains to consider odd $n$
with both endpoints in one gap.

\begin{lemma}[The gap case for odd $n$]\label{lem:odd-gap}
Let $n=2m+1\ge5$, let $p$ be a nonreflection, and let $F$ be a
minimizing lift of its destination map $D_c$.
Suppose $\kappa\ge2$, $e_1=1-m$, and the two complementary arcs
from $0$ to $c+1$ do not both contain an edge position incident to $P$.
Then $D_c=F\bmod n$ can be realized by a word of length at most
$N-1$, with initial and final cursor vertices $0,c$.
\end{lemma}

\begin{proof}
Lemma~\ref{lem:gap} gives a word of at most $N$ letters.
If its length is $N$, we show that $D_c$ preserves two cyclic intervals
of sizes $m$ and $m+1$. Lemma~\ref{lem:blocks} then gives the strict bound.

\emph{The largest gap.}
Equations \eqref{eq:equality} and \eqref{eq:gap-equality} imply
\[
 a_P=\kappa+1,\qquad b_P=\kappa-1,\qquad |P|=2\kappa.
\]
Indeed, every nontrivial cycle outside $P$ contributes at least one
arrow of each sign; since $a=z+1$, $b=z-1$, and $z=\kappa+q$,
all these bounds must be exact.

Neither $0$ nor $1$ belongs to $P$, since otherwise both complementary
arcs would meet the incident edge position $0$.
The arrow from $1$ in $\widehat F$ has length $m-1$ and lies in a gap of $P$.
That gap has at least $m$ vertices, while
\eqref{eq:gapsizes} bounds every gap by $h=m$.
Thus the largest gap has size $B=m$, and
\[
 \sum_jb_j=n-2\kappa\ge m.
\]
Hence $m\ge2\kappa-1\ge3$.

\emph{Reduction to $\kappa=2$.}
By the odd row of \eqref{eq:equality-table}, $E=0$.
Equations \eqref{eq:gap-equality} and \eqref{eq:KT} therefore give
$(\kappa-1)^2=K^2\le T$. Moreover,
$\sum_jb_j^2\le m^2+(n-2\kappa-m)^2$.
Combining this with \eqref{eq:P-linear} in \eqref{eq:KT} gives
\[
 T\le m^2+(n-2\kappa-m)^2-2Q+4\kappa(n-m-\kappa)=1.
\]
Thus $\kappa=2$ and $T=1$.
Both upper bounds used to estimate $T$ must be equalities. Hence
\[
 4m-3=\Delta_P\le\Delta_P^{\rm lin}+1\le4m-3.
\]

\emph{The invariant intervals.}
Translate the largest gap to $\{m+1,\ldots,2m\}$, translating both
cursor residues along with the vertices.
The linear permutation from Lemma~\ref{lem:P-displacement}, on
$\{0,\ldots,m\}$, has two
positive and two negative arrows. Equality in \eqref{eq:linear}
forces positive sources $0,1$ and targets $m-1,m$, with the
negative arrows returning. Thus $P=\{0,1,m-1,m\}$.
By the equality condition in Lemma~\ref{lem:P-displacement},
exactly one positive arrow crosses the cut, and none crosses negatively.
If $e$ is the unique positive crossing displacement, then
$2e-n=1$, so $e=m+1$; after cutting it becomes $-m$.
Thus the crossing arrow is $m\to0$, and the translated shifted lift satisfies
\[
 \widehat F(m)=n,\qquad \widehat F(m-1)=1,\qquad
 \widehat F(\{0,1\})=\{m-1,m\}.
\]
All other vertices lie in the invariant gaps
$\{2,\ldots,m-2\}$ and $\{m+1,\ldots,2m\}$.
Subtracting one from the destinations now shows that $F=\widehat F-1$
preserves $[0,m)$ and $[m,n)$. These intervals have sizes $m,m+1$.
Since the vertex map is not a reflection, Lemma~\ref{lem:blocks}
gives a word of at most $N-1$ letters with the prescribed cursor
vertices. Translating back realizes $D_c$ with initial and final cursor vertices
$0,c$.
\end{proof}

\begin{theorem}[Strict upper bound for nonreflections]\label{thm:nonreflection}
If $p$ is not a circular reflection, then $\ell(p)\le N-1$.
\end{theorem}
\begin{proof}
For $n=4$, \eqref{eq:shift-bounds} makes every $e_i$ nonnegative,
so $\kappa=1$ and Corollary~\ref{lem:ell-one} applies.
For $n\ge5$, suppose $\ell(p)=N$ and choose the lift in
Lemma~\ref{lem:phase}. If both arcs meet an edge incident to $P$,
Lemma~\ref{lem:arcs} gives $\ell(p)\le N-1$ because $\lambda_{\widehat F}(0)\ge3$.
Otherwise apply Lemma~\ref{lem:gap} for even $n$ and
Lemma~\ref{lem:odd-gap} for odd $n$ to obtain the same bound.
This contradicts $\ell(p)=N$.
\end{proof}

\subsection{Circular reflections}

We now apply Lemma~\ref{lem:two-intervals} to circular reflections.
The reverse inequality will follow from the lower bound in the next section.

\begin{lemma}[Words for reflections]\label{lem:reflection-words}
For $p_r(i)=r-i\pmod n$,
\[
 \ell(p_r)\le N-\delta(r,1).
\]
\end{lemma}

\begin{proof}
We recover the upper bound in \cite[Theorem 1]{Antiufeev}.
Reverse consecutive intervals $[u,u+a)$ and $[u+a,u+n)$, where
$b=n-a$ and $\{a,b\}=\{m,n-m\}$. Their common vertex map is
$D(i)=k-i$, where $k=2u+a-1$.
Put $R_0=\binom a2+\binom b2$. Lemma~\ref{lem:two-intervals} gives
$R_0$ exchanges and $R_0$ rotations, hence a word of length $2R_0=N-m$.
The following choices give initial cursor vertex $0$:
\[
\begin{array}{c|c|c|c|c}
 &a&u&k&\text{cursor endpoint}\\ \hline
 n=2m+1&2\lceil m/2\rceil&1-a/2&1&m\text{ or }m+1\\
 n=2m,\ m\text{ even}&m&1-m/2&1&m\\
 n=2m,\ m\text{ odd}&m&-(m-1)/2&0&m-1
\end{array}
\]
In the first two rows, $0$ is the unique middle edge of the even
interval. In the last row, the translated pair $(A_1,B_0)$ is
$(0,m-1)$.
The required final cursor vertex is $c=k-r\pmod n$, by \eqref{eq:destination}.
In each row, reaching $c$ from a listed endpoint requires
$m-\delta(r,1)$ rotations: for odd $n$ choose the nearer endpoint,
and for even $n$ use antipodal distance. The resulting word has
length $N-\delta(r,1)$.

\end{proof}

\section{The sharp lower bound}\label{sec:lower}

We prove Antiufeev's lower bound \cite[Theorems 1--2]{Antiufeev}
using the independent argument in \cite[Theorem 4.1 and Appendix A]{LRX}.

\begin{theorem}[Antiufeev's lower bound]\label{thm:lower}
Every word representing $p_*=[1,0,n-1,n-2,\ldots,2]$ has length at least $N$.
\end{theorem}

Fix a shortest word $w$ for $p_*$, and put $q=\taucount{w}$.

\subsection{Exchanged pairs and invariant intervals}

\begin{lemma}[The two-colour partition]\label{lem:two-colour}
No pair of labels is exchanged twice. The labels admit a colouring
with two colours such that a pair is exchanged if and only if its
labels have the same colour. Each nonempty colour class occupies the
same cyclic interval throughout the word. If the class sizes are $a,b$, then
\begin{equation}\label{eq:lower-q}
 a+b=n,\qquad q=\binom a2+\binom b2.
\end{equation}
\end{lemma}
\begin{proof}
Suppose $w=u\tau v\tau t$, with the displayed exchanges swapping
the same labels $x,y$. Delete these two letters. Since the generators
act on positions, between the deletions the new configuration differs
from the old one only by interchanging the names $x,y$. After the
second deletion the configurations agree. Thus $uvt$ represents $p_*$,
contradicting minimality.

For distinct labels $x,y,z$, the target reverses their cyclic order.
Only exchanging two of them changes that order. If $E(x,y)$ indicates
whether the pair is exchanged, then
\[
 E(x,y)+E(x,z)+E(y,z)\equiv1\pmod2.
\]
Fix $z$, give it colour $0$, and give each other label $x$ colour
$1-E(z,x)$. The identity says that exactly the same-colour pairs
are exchanged, and gives \eqref{eq:lower-q}.

Every vertex retains its colour: rotations leave labels fixed and
exchanges are monochromatic. Labels in distinct connected components
of one colour could never meet, contrary to their required exchange.
Thus every nonempty colour class is one cyclic interval.

The parity and two-colour argument is from
\cite[proof of Proposition 4.2]{CayleyPyRL}. The exclusion of repeated
exchanges and the interval structure follow
\cite[Appendix A, Steps 1--3]{LRX}. Compare the complete-graph case of
Harary's balance theorem
\cite[Section 1, Structure Theorem for Balance]{HararyKabell}.
\end{proof}

For the next two lemmas, assume $a,b\ge2$. By \eqref{eq:lower-q},
it remains to prove $\sigcount{w}\ge ab$.

Translate the vertex numbering so that the two intervals are
\[
 A=\{0,\ldots,a-1\},\qquad B=\{a,\ldots,n-1\}.
\]
Write $c_0,c_1\in\{0,\ldots,n-1\}$ for the initial and final
cursor vertices. Index a label by its initial vertex $x$ in these
translated coordinates, and let $v_x$ be its current vertex in
$\{0,\ldots,n-1\}$. No exchange crosses either boundary, so $v_x$
is also its lifted position. To estimate the rotations, we use the
contracted coordinates from \eqref{eq:contract}.
For $J=c+nk$, with $0\le c<n$, put
\begin{equation}\label{eq:lower-position}
 \Phi_x=f_J(v_x)=v_x-\mathbf1_{\{v_x>c\}}+k.
\end{equation}
By Lemma~\ref{lem:coordinates}, exchanges preserve these coordinates,
whereas each rotation changes exactly one of them by one.
Use $0,1$ to denote the initial and final states.
The next two lemmas reformulate
\cite[Appendix A, Steps 5 and 7]{LRX} in these coordinates.

\begin{lemma}[Endpoint symmetry]\label{lem:lower-endpoints}
There is $\varepsilon\in\{0,1\}$ such that
\begin{equation}\label{eq:lower-cursors}
 c_0+c_1+2=a+\varepsilon n.
\end{equation}
There are integers $K_A,K_B$ such that
\begin{equation}\label{eq:lower-sums}
 \Phi_x(0)+\Phi_x(1)=K_I\quad(x\in I,\ I=A,B).
\end{equation}
\end{lemma}
\begin{proof}
Every pair inside either interval is exchanged once, so each interval
is reversed. The label initially at $x$ is $x-c_0\pmod n$ in the
original numbering; its destination under $p_*$ is
$c_1+1-(x-c_0)$. On $A$ this equals $a-1-x$ modulo $n$, giving
\eqref{eq:lower-cursors}.

The endpoint positions sum to $a-1$ on $A$ and $a+n-1$ on $B$.
By \eqref{eq:lower-cursors}, the two indicators in
\eqref{eq:lower-position} sum to $1-\varepsilon$ and $2-\varepsilon$,
respectively. Substitution in \eqref{eq:lower-position} shows that
$\Phi_x(0)+\Phi_x(1)$ is constant on each interval.
\end{proof}

\subsection{The rotation count}

\begin{lemma}[Rotations between the two intervals]\label{lem:lower-rotations}
For $a,b\ge2$,
\begin{equation}\label{eq:lower-rotation-bound}
 \sigcount{w}\ge\floor{(a^2+b^2)/2}\ge ab.
\end{equation}
\end{lemma}
\begin{proof}
There are exchanges in both intervals, so the cursor visits a boundary
position $a-1$ or $n-1$. Fix one such state $s$. For each interval $I$,
the coordinates $\Phi_x(s)$, $x\in I$, are consecutive integers:
the contracted edge is at a boundary, not inside $I$.

Apply Lemma~\ref{lem:coordinates} before and after this same state.
Using Lemma~\ref{lem:lower-endpoints},
\[
 \begin{aligned}
 \sigcount{w}
 &\ge\sum_{I=A,B}\sum_{x\in I}
   \bigl(|\Phi_x(s)-\Phi_x(0)|+|\Phi_x(1)-\Phi_x(s)|\bigr)\\
 &\ge\sum_{I=A,B}\sum_{x\in I}|2\Phi_x(s)-K_I|\\
 &\ge\floor{a^2/2}+\floor{b^2/2}.
 \end{aligned}
\]
For the last step, after translating each sequence of consecutive
integers, use
\[
 \sum_{j=0}^{r-1}|2j-t|\ge\floor{r^2/2}.
\]
The left side is convex and symmetric about $t=r-1$, where it has
the stated value; see \cite[Appendix B.3]{LRX}.

If $a,b$ are both odd, \eqref{eq:lower-cursors} makes $c_1-c_0$
odd. Since $n$ is even, $\sigcount{w}$ is odd, whereas the displayed bound
is even; it improves by one. In every case,
$\sigcount{w}\ge\floor{(a^2+b^2)/2}\ge ab$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lower}]
If one class is empty, $q=N$. If one is a singleton, then
$q=\binom{n-1}{2}$. A shortest word contains no adjacent $\tau$'s,
so $\sigcount{w}\ge q-1$ and
\[
 |w|\ge(n-1)(n-2)-1\ge N\qquad(n\ge5).
\]
For $n=4$, this gives $|w|\ge5$. All three generators are odd,
whereas $p_*=[1,0,3,2]$ is even; hence $|w|\ge6$.

For $a,b\ge2$, Lemmas~\ref{lem:two-colour} and~\ref{lem:lower-rotations} give
\[
 |w|=q+\sigcount{w}\ge\binom a2+\binom b2+ab=N.
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Section~\ref{sec:upper} gives $\ell(p)\le N$ for every $p\in S_n$.
Theorem~\ref{thm:nonreflection} gives $\ell(p)\le N-1$ for every
nonreflection. For a reflection $p_r(i)=r-i$, Lemma~\ref{lem:reflection-words}
gives $\ell(p_r)\le N-\delta(r,1)$, which is strictly less than $N$
unless $r=1$. Finally, $p_1=p_*$ has word length at least $N$ by
Theorem~\ref{thm:lower}. Thus it is the unique element of maximal
word length, and vertex transitivity gives the diameter.
\end{proof}

\begin{corollary}[Antiufeev's reflection formula]\label{cor:reflections}
For $p_r(i)=r-i\pmod n$,
\[
 \ell(p_r)=N-\delta(r,1).
\]
\end{corollary}
\begin{proof}
The upper bound is Lemma~\ref{lem:reflection-words}. The relation
$p_r\sigma^{r-1}=p_*$ gives $N\le \ell(p_r)+\delta(r,1)$ by
Theorem~\ref{thm:lower} and the triangle inequality. This proves the
reverse bound and recovers \cite[Theorem 1]{Antiufeev}.
\end{proof}

\paragraph{Use of AI.}
The author used ChatGPT (OpenAI) to assist with exploring and developing
proof ideas and with drafting and revising the manuscript.

\end{document}